\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A Dittert-like inequality for homogeneous stable polynomials},
  pdfauthor={Yair Lavi}
}

\title{A Dittert-like inequality for homogeneous stable polynomials}
\author{Yair Lavi}
\date{29 October 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove a coefficient inequality for every homogeneous real stable
polynomial \(P(s,x_1,\ldots,x_n)\) of degree \(n\ge1\) with
nonnegative coefficients. If \(P(1,0,\ldots,0)=1\),
\(r_i=\partial_{x_i}P(1,0,\ldots,0)\), and \(\sum_i r_i=n\), the following
inequality holds, where brackets denote coefficient extraction:
\[
 [x_1\cdots x_n]P(0,x_1,\ldots,x_n)
 +2-\prod_i r_i-P(0,1,\ldots,1)
 \ge \frac{n!}{n^n}.
\]
Equality holds exactly for \(P=(s+\sum_i x_i/n)^n\). The normalizations
can be removed by rescaling \(P\) and the \(x_i\). We give applications
to permanents, mixed discriminants, subpermanents, and stable
combinatorial measures.
In particular, the theorem gives an independent proof of Dittert's
conjecture for nonnegative matrices in every dimension.


\end{abstract}

\section{Introduction}

For an \(n\)-by-\(n\) nonnegative matrix \(A=(a_{ij})\) with
\(n\ge1\) and \(\sum_{i,j}a_{ij}=n\), write
\[
 M=\operatorname{per}A=\sum_{\pi\in S_n}\prod_i a_{i,\pi(i)},\qquad
 R=\prod_i\left(\sum_j a_{ij}\right),\qquad
 C=\prod_j\left(\sum_i a_{ij}\right),\qquad
 \gamma_n=\frac{n!}{n^n}.
\]
Thus \(R\) is the product of row sums and \(C\) the product of column
sums. Dittert's conjecture asserts that
\[
 M+2-R-C\ge\gamma_n,
\]
with equality exactly when \(a_{ij}=1/n\) for all \(i,j\).
A nonnegative matrix is \textbf{doubly stochastic} if every row and column
sums to \(1\). For such a matrix \(A\), we have \(R=C=1\), so this reduces to
\(\operatorname{per}A\ge\gamma_n\), the
van der Waerden theorem proved by Egorychev \cite{E81} and Falikman \cite{F81}.

Minc recorded the conjecture in 1983, noting that E. T. H. Wang had
communicated it to him and had said it was ``apparently due to Eric
Dittert'' \cite[p.~249]{M83}. Sinkhorn proved the case \(n=2\) and showed that
every global minimizer of \(M+2-R-C\) has \(M>0\) \cite{S84}. Hwang showed that
any such minimizer with all entries strictly positive is uniform \cite{H86},
and proved \(n=3\) \cite{H87}. Cheon and Wanless \cite{CW12} showed that any global
minimizer has no \(r\times(n-r)\) zero submatrix for \(1\le r<n\),
and that, up to row and column permutations, its zero entries cannot
form a single rectangular block.

Pang proved \(n\ge17\) \cite{P26}, and Kafidov proved \(n=16\) \cite{K26}.
In July 2026, Nascimento's repository assembled a working-proof chain
covering every dimension, described there as under review \cite{N26}.
Dai et al.~submitted a proof for every dimension to arXiv on 30 July
2026; it became public in October \cite{D26}. Our stable-polynomial theorem
gives an independent proof of the matrix conjecture.

For a matrix of arbitrary positive total sum \(S\), the same
homogeneous inequality has the scale-free form
\[
 M+(2-\gamma_n)(S/n)^n\ge R+C,
\]
with equality exactly when every entry is \(S/n^2\).

A nonzero real polynomial is \textbf{real stable} if it has no zero when all
its arguments have positive imaginary parts.
A polynomial \(q(x_1,\ldots,x_n)\) is \textbf{doubly stochastic} if
it is homogeneous of degree \(n\), has nonnegative coefficients, and
satisfies \(\partial_iq(\mathbf1)=1\) for every \(i\), where
\(\mathbf1\) is the vector of ones. Euler's identity then gives
\(q(\mathbf1)=1\).
Write \([x^\nu]q\) for the coefficient of \(x^\nu\) in \(q\).

Gurvits \cite[Fact 2.2, Corollary 2.5 and Theorem 5.7]{G08} generalized the van der
Waerden theorem to a sharp coefficient bound for doubly stochastic real
stable polynomials:

\textbf{Gurvits's theorem.} Let
\(n\ge1\) and let \(q\) be a real stable doubly stochastic polynomial
in \(n\) variables. Then
\[
 [x_1\cdots x_n]q\ge\gamma_n.
\]
Equality holds exactly for \(q=((x_1+\cdots+x_n)/n)^n\).

For a doubly stochastic matrix \(A=(a_{ij})\), form
\[
 q_A(x)=\prod_{j=1}^n\left(\sum_{i=1}^n a_{ij}x_i\right).
\]
This polynomial is homogeneous of degree \(n\) with nonnegative
coefficients. It is real stable because every factor has positive
imaginary part when all \(x_i\) do. The column sums give
\(q_A(\mathbf1)=1\), and the row sums give
\(\partial_iq_A(\mathbf1)=\sum_j a_{ij}=1\). Moreover,
\([x_1\cdots x_n]q_A=\operatorname{per}A\). Gurvits's theorem thus
gives the van der Waerden bound. At equality,
\(q_A=(\sum_i x_i/n)^n\); uniqueness of the normalized linear factors
gives \(a_{ij}=1/n\) for all \(i,j\).

Our goal is to extend Dittert's conjecture to the
same polynomial setting, retaining its two deficit terms. Theorem 1.1
does so for every \(n\ge1\), with the sharp constant and equality case.

The resulting bounds cover permanents, mixed discriminants, sums of
subpermanents, and stable combinatorial measures.

\textbf{Theorem 1.1.} Let \(n\ge1\), and let \(P(s,x_1,\ldots,x_n)\) be
homogeneous of degree \(n\), real stable, and have nonnegative coefficients.
Suppose
\[
 P(1,0)=1,\qquad r_i=\partial_{x_i}P(1,0),\qquad
 \sum_{i=1}^n r_i=n.
\]
Define
\[
 q(x)=P(0,x),\quad M=[x_1\cdots x_n]q,\quad
 R=\prod_i r_i,\quad C=q(\mathbf1),\quad \Delta=2-R-C.
\]
Then \(\Delta\ge0\) and
\[
 M+\Delta\ge\gamma_n.                                      \tag{1.1}
\]
Equality holds if and only if
\[
 P(s,x)=\left(s+\frac{x_1+\cdots+x_n}{n}\right)^n.             \tag{1.2}
\]

When \(R=C=1\), the deficit \(\Delta\) vanishes and (1.1) becomes
\(M\ge\gamma_n\). For a polynomial \(q\) satisfying Gurvits's
hypotheses, i.e., a homogeneous real stable polynomial of degree \(n\)
in \(n\) variables with nonnegative coefficients and
\(\partial_iq(\mathbf1)=1\) for every \(i\), apply Theorem 1.1 to
\(P(s,x)=q(x+s\mathbf1)\). This substitution preserves stability
because every \(x_i+s\) lies in the upper half-plane whenever all
arguments do, and it preserves nonnegative coefficients. Euler's identity
gives \(q(\mathbf1)=1\), so \(P(1,0)=1\), \(r_i=1\) for every \(i\),
and \(C=P(0,\mathbf1)=1\); hence \(R=C=1\). Moreover,
\(M=[x_1\cdots x_n]q\). Thus (1.1) gives Gurvits's bound, and the
equality case (1.2) gives his equality characterization.

The distinguished variable \(s\) specifies the reference point at which
the derivatives \(r_i\) are measured. We call it the anchor variable.
It is part of the data: the restriction \(q=P(0,\cdot)\) alone need not
determine the anchor derivatives. For
\(P(s,x)=\prod_j(s+\sum_i a_{ij}x_i)\), the theorem's \(M,R,C\)
are precisely the permanent, row-sum product, and column-sum product
defined above.

\textbf{Corollary 1.2 (without an anchor).} Let \(q\) be a nonzero
homogeneous real stable polynomial of degree \(n\ge1\) in \(n\)
variables with nonnegative coefficients. Let \(T=q(\mathbf1)>0\) and
\(d_i=\partial_iq(\mathbf1)\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \textbf{Normalized form.} If \(T=1\), put \(M=[x_1\cdots x_n]q\),
  \(R=\prod_i d_i\), and \(C=1\). Then
  \(M+2-R-C\ge\gamma_n\), with equality exactly for
  \(q=(\sum_i x_i/n)^n\).
\item
  \textbf{Scale-free form.} For arbitrary \(T>0\),
  \[
   [x_1\cdots x_n]q+T-\frac{\prod_i d_i}{T^{n-1}}
   \ge\gamma_n T,                                             \tag{1.3}
  \]
  with equality exactly when \(q=T(\sum_i x_i/n)^n\).
\end{enumerate}

\textbf{Proof.} For the normalized polynomial \(q/T\), the quantities in
Theorem 1.1 are \(R=\prod_i d_i/T^n\) and \(C=1\).
The polynomial \(P(s,x)=q(x+s\mathbf1)/T\) satisfies the hypotheses of
Theorem 1.1. Stability follows because each \(x_i+s\) has positive
imaginary part when all arguments do. Euler's identity gives
\(\sum_i d_i=nT\), so the anchor derivatives sum to \(n\), while
\(P(0,\mathbf1)=1\). Multiplying (1.1) by \(T\) proves (1.3);
the case \(T=1\) gives (a), and restricting (1.2) to \(s=0\)
gives the equality cases. \(\square\)

The conclusion also applies to a degree-\(n\) stable polynomial
\(f(z_1,\ldots,z_m)\) with nonnegative coefficients and any
nonnegative \(m\)-by-\(n\) matrix \(B\) satisfying
\(B\mathbf1_n=\mathbf1_m\): use \(q(x)=f(Bx)\) in (1.3).
Every component of \(Bx\) has positive imaginary part when all
\(x_i\) do. Thus this substitution preserves stability, and
\(q(\mathbf1_n)=f(\mathbf1_m)=T\). After normalizing by \(T\),
the corresponding \(R\) is
\(T^{-n}\prod_i\sum_a B_{ai}\partial_a f(\mathbf1_m)\),
and \(C=1\). Homogeneity and nonnegative coefficients remain
hypotheses throughout.

The marked-variable theorem has a scale-free form as well.

\textbf{Corollary 1.3.} Let \(Q(s,x_1,\ldots,x_n)\) satisfy the stability,
homogeneity, and coefficient hypotheses of Theorem 1.1. Suppose
\(a=Q(1,0)>0\), put \(d_i=\partial_{x_i}Q(1,0)\), and assume
\(t=(\sum_i d_i)/(na)>0\). Here put
\(M=[x_1\cdots x_n]Q(0,x)\),
\(R=\prod_i d_i/a^{n-1}\), and \(C=Q(0,\mathbf1)\). Then
\[
 M+(2-\gamma_n)at^n-R-C\ge0.                              \tag{1.4}
\]
Equality holds exactly when
\(Q(s,x)=a(s+(t/n)\sum_i x_i)^n\).

\textbf{Proof.} Apply Theorem 1.1 to \(Q(s,x/t)/a\) and multiply its
inequality by \(at^n\). The equality case in the matrix statement at
the start of this section follows from uniqueness of the monic linear
factors in \(Q(s,x)=\prod_j(s+\sum_i a_{ij}x_i)\).
\(\square\)

\textbf{Proof strategy.} Write \(F_1=M+\Delta\) and choose a global minimizer.
Section 2 proves that a global minimizer exists; Section 3 turns
minimality into equations for the anchor and input directions. For
\(n\ge4\), the spectral-residue
construction in Section 4 gives a capacity bound and, crucially, \(M>0\)
at the minimizer. The stationarity equations then give an upper bound
for one covariance, while replacement monomials give a lower bound for
the same quantity (Section 5). Section 6 shows that these bounds are
incompatible unless every \(r_i=1\): exact rational comparisons handle
\(4\le n\le8\), and one analytic comparison handles \(n\ge9\).
When the \(r_i\) are all one, the anchor equation and Gurvits's
coefficient inequality finish the argument. Degree two is direct;
degree three uses a separate determinantal reduction (Sections 7--8).
The cited hyperbolicity, representation, and coefficient theorems are
identified where used; the remaining inequalities and finite comparisons
are proved in the paper.

\section{Hyperbolic coordinates and compactness}

For \(n=1\), the hypotheses of Theorem 1.1 force \(P(s,x)=s+x\),
which satisfies (1.1) with equality. For the remainder of its proof,
assume \(n\ge2\).

\textbf{Definition 2.1 (admissible class and objective).} A \textbf{normalized
admissible polynomial} \(P(s,x_1,\ldots,x_n)\) is homogeneous of degree
\(n\), real stable, has nonnegative coefficients, and satisfies
\(P(1,0)=1\) and \(\sum_i\partial_{x_i}P(1,0)=n\). Its quantities
\(M,R,C,\Delta\) retain the meanings in Theorem 1.1. For
\(\alpha>0\), set \(F_\alpha(P)=M+\alpha\Delta\).

Let \(V\) be a finite-dimensional real vector space and
\(h:V\to\mathbb R\) a homogeneous polynomial of degree \(n\). A vector \(e\)
with \(h(e)>0\) is a \textbf{hyperbolicity direction} if
\(t\mapsto h(te+y)\) has only real zeros for every real vector \(y\).
Normalize \(h(e)=1\), and define the \(e\)-eigenvalues by
\[
 h(te+y)=\prod_{j=1}^n(t+\lambda_j(y)).                       \tag{2.1}
\]
For a direction \(v\), write
\(D_v h(y)=\left.\frac{d}{dt}h(y+tv)\right|_{t=0}\).
The mixed polarization in \(n\) directions is the constant derivative
\(D_{v_1}\cdots D_{v_n}h\); no factor \(1/n!\) is included.
The closed hyperbolicity cone is
\(K=\{y:\lambda_j(y)\ge0\text{ for all }j\}\); its interior consists
of vectors with all eigenvalues positive. We use the standard cone facts:
\(K\) is convex, every interior vector is a hyperbolicity direction with
the same cone, and directional derivatives in cone directions have
nonnegative mixed polarizations. The first two facts are due to Gårding
\cite{Ga59}; the mixed-polarization and stable-polynomial forms are discussed
in \cite{G04,G08}. Nonnegativity of mixed polarizations extends to directions
in \(\partial K\) by approximating them with interior cone directions.

\textbf{Construction 2.2 (hyperbolic coordinates).} For a normalized
admissible polynomial we may take \(h=P\),
\(e=(1,0,\ldots,0)\), and \(v_i\) the coordinate vector for \(x_i\).
Here \(e\) lies on the boundary of the nonnegative orthant, so its
hyperbolicity does not follow directly from stability. To justify
this choice, stability and homogeneity first
give hyperbolicity in every strictly positive coordinate direction:
a nonreal zero on a real affine line would contradict stability or its
complex conjugate. Letting such directions tend to \(e\) preserves
real-rootedness, because the leading coefficient tends to \(P(e)=1\).
The nonnegative orthant lies in the closed cone, and \(P(e)>0\) places
\(e\) in its interior. Thus, more generally, we work with
\[
 \begin{aligned}
 P(s,x)&=h\left(se+\sum_i x_iv_i\right),
       &e&\in\operatorname{int}K,\quad v_i\in K,\\
 S&=\sum_i v_i,
       &r_i&=D_{v_i}\log h(e),\quad \sum_i r_i=n.
 \end{aligned}                                               \tag{2.2}
\]

Conversely, (2.2) is stable and has nonnegative coefficients. For stability,
the imaginary part of its argument lies in the interior of \(K\).
If \(b\) is interior, hyperbolicity in direction \(b\) implies
\(h(a+ib)\ne0\) for real \(a\). Nonnegative coefficients follow from
the nonnegative mixed polarizations in cone directions. Consequently,
(2.2) gives an equivalent description of the normalized admissible
class; the anchor \(e\) need only lie in \(\operatorname{int}K\), even
when it is outside the original coordinate orthant.

\textbf{Lemma 2.3 (compactness and nonnegative deficit).} For each fixed
\(n\ge2\), the normalized admissible class is compact. Every member
satisfies \(R,C\le1\), hence
\(\Delta\ge0\), and \(P(1,\mathbf1)\le2^n\).

\textbf{Proof.} The trace \(\sum_j\lambda_j(y)=D_y\log h(e)\) is linear in \(y\).
In particular the eigenvalues of \(S\) are nonnegative and sum to \(n\),
so AM--GM gives \(C=h(S)\le1\). Likewise \(R\le1\), proving
\(\Delta\ge0\). Moreover
\(P(1,\mathbf1)=\prod_j(1+\lambda_j(S))\le2^n\).
All coefficients of a normalized admissible polynomial are therefore
bounded. The class is closed: a coefficientwise limit of stable polynomials
is stable or zero, by Hurwitz's theorem, and the coefficient of \(s^n\)
remains one. The class is consequently compact in its finite-dimensional
coefficient space. \(\square\)

\textbf{Definition 2.4 (Hessian form and lineality).} For any interior \(a\), write
\[
 H_a(u,w)=-D_uD_w\log h(a).
\]
The \textbf{lineality space} is \(K\cap(-K)\). We read vector identities
below modulo this space.

\textbf{Lemma 2.5 (Hessian kernel).} The form \(H_e\) is positive
semidefinite, with kernel equal to the lineality space. If \(u\) lies
in that space, then \(h(a+tu)=h(a)\) for every \(a\) and real \(t\);
in particular, directional derivatives of \(h\) in \(u\) vanish.

\textbf{Proof.} At the normalized anchor, (2.1) gives
\(H_e(u,u)=\sum_j\lambda_j(u)^2\ge0\). Zero norm implies
\(u,-u\in K\). At any interior \(a\), these two inclusions force
all eigenvalues of \(u\) relative to \(a\) to vanish, so
\(h(a+tu)=h(a)\) for every real \(t\). Polynomial identity extends
this equality to every \(a\). The converse follows by differentiation.
\(\square\)

\textbf{Lemma 2.6 (bounds at a minimizing polynomial).} If
\(\alpha>\gamma_n\) and \(P\) minimizes \(F_\alpha\) over the normalized
admissible class, then
\[
 \Delta\le\gamma_n/\alpha<1,\quad R,C>0,\quad r_i>0,
 \qquad \alpha C-M\ge\alpha-\gamma_n>0.                    \tag{2.3}
\]
In particular, \(S\) is interior. Individual \(v_i\) may lie on the
boundary, and \(M\) need not yet be positive.

\textbf{Proof.} The uniform power (1.2) has value \(\gamma_n\), so
\(M+\alpha\Delta\le\gamma_n\) at a global minimizer. By Lemma 2.3,
\(\Delta\ge0\) and \(R,C\le1\). Thus \(C,R\ge1-\Delta\) and
\(M\le\gamma_n-\alpha\Delta\), giving (2.3). Since \(C=h(S)>0\)
and \(S\in K\), the vector \(S\) is interior. \(\square\)

The proof now needs information that holds at a minimizer even when
some input directions lie on the boundary. The two admissible variations
in Section 3 provide it.

\section{Variations at a minimizing polynomial}

\subsection{Varying the anchor}

\textbf{Lemma 3.1 (anchor stationarity).} Let \(\alpha>\gamma_n\), and let
\(P\) be a global minimizer of \(F_\alpha\). Set
\(u_i=(r_i-1)/r_i\) and
\(a_\alpha=(\alpha C-M)/(\alpha R)>0\). Then
\[
 \sum_i u_iv_i=a_\alpha(e-S),\qquad
 e=\sum_i\left(1+\frac{u_i}{a_\alpha}\right)v_i
 \quad\text{modulo lineality}.                             \tag{3.1}
\]
No positivity of \(M\) or interiority of the individual \(v_i\) is
required.

\textbf{Proof.} Fix a representation (2.2). For an arbitrary real
direction \(w\), put
\[
 e_t=e+tw,\qquad \beta(t)=\frac{n}{D_S\log h(e_t)},\qquad
 P_t(s,x)=\frac{h(se_t+\beta(t)\sum_i x_iv_i)}{h(e_t)}.        \tag{3.2}
\]
For sufficiently small positive and negative \(t\), \(e_t\) is interior,
\(h(e_t)>0\), and \(\beta(t)>0\). Section 2 proves stability and
coefficient nonnegativity. The anchor value is one and the anchor
derivatives sum to \(n\), so this is a two-sided admissible variation.
At zero, \(\beta=1\) and \(\beta'/\beta=H_e(S,w)/n\).
Homogeneity gives \(D_y\log h(y)=n\). Differentiating this Euler
identity at \(y=e\) in direction \(w\) yields
\(D_w\log h(e)=H_e(e,w)\).
The quantities \(M,C\) acquire the factor \(\beta^n/h(e_t)\), whereas
\(R(t)=\beta^n\prod_iD_{v_i}\log h(e_t)\). Thus, at zero,
\[
 \begin{split}
 M'&=M[H_e(S,w)-H_e(e,w)],\quad C'=C[H_e(S,w)-H_e(e,w)],\\
 R'&=R\left[H_e(S,w)-\sum_i\frac{H_e(v_i,w)}{r_i}\right].
 \end{split}
\]
These undivided formulas also apply when \(M=0\). Consequently, writing
\(T_\alpha=\alpha(R+C)-M\),
\[
 \left.\frac d{dt}F_\alpha(P_t)\right|_0
 =H_e\left(\alpha R\sum_i\frac{v_i}{r_i}
       -T_\alpha S+(\alpha C-M)e,w\right).                  \tag{3.3}
\]
Since (3.3) vanishes for every \(w\),
its first argument belongs to lineality by Lemma 2.5.
Rearrangement gives (3.1).
The coefficients in the last sum need not be nonnegative. The vector
represented by their combination is nevertheless the interior anchor.
\(\square\)

\subsection{Scaling and adding input directions}

\textbf{Lemma 3.2 (input stationarity and replacement).} Let \(n\ge2\),
and let \(P\) minimize \(F_1\). Set
\[
 T=R+C-M,\qquad a=(C-M)/R,\qquad b=(R-M)/C.
\]
For every \(i\), the input derivative \(\mu_i=D_{v_i}\log h(S)\)
satisfies
\[
 C\mu_i=M-R+Tr_i,\qquad
 \mu_i=1+(1+b)(r_i-1).                                    \tag{3.4}
\]
For \(i\ne j\), define the constant mixed derivative
\[
 A_{ij}=D_{v_j}\prod_{\ell\ne i}D_{v_\ell}h.
\]
Then
\[
 A_{ij}\ge L_{ij}:=M+R(r_j/r_i-1),\qquad A_{ij}\ge0.        \tag{3.5}
\]
These conclusions hold for boundary input directions.

\textbf{Proof.} Since \(1>\gamma_n\), Lemma 2.6 gives \(R,C>0\).
Scale one input to \((1+t)v_i\) and then all inputs by
\(n/(n+tr_i)\). This is admissible for both signs of small \(t\),
including boundary inputs. The derivatives of \(M,R,C\) are respectively
\(M(1-r_i),R(1-r_i),C(\mu_i-r_i)\). Stationarity of \(F_1\) gives
(3.4).

For \(i\ne j\), instead replace \(v_i\) by \(v_i+tv_j\), \(t\ge0\),
and scale all inputs by \(n/(n+tr_j)\). The first derivative of the
objective is \(A_{ij}-Rr_j/r_i+Tr_j-C\mu_j\). It is nonnegative
at a minimum, so (3.4) gives the first inequality in (3.5).
The second follows from nonnegative polarization. Only addition
of a cone direction was used, so no interiority of \(v_i\) is needed.
In the polynomial \(q\), \(A_{ij}\) is twice the coefficient of
\(x^{\mathbf1-e_i+e_j}\), where now \(e_i\) denotes a coordinate vector
in the exponent space. The factor two comes from differentiating twice
in variable \(j\). \(\square\)

Lemmas 3.1--3.2 are the variational input to the rest of the proof.
Their quantitative use requires \(M>0\), which will follow from the
capacity estimate in Section 4.

\section{Spectral residues and the capacity estimate}

We need a lower bound for \(M\) that remains valid when the capacity
infimum is not attained. Spectral residues give, for each positive
argument of \(q\), a nonnegative array with controlled row and column
margins. A flow argument will turn that array into a uniform capacity
bound.

\subsection{Intrinsic positive linear functionals}

\textbf{Lemma 4.1 (positive spectral residues).} For each real direction
\(y\), there are linear functionals \(w_j^y\), one for each
\(e\)-eigenvalue \(\lambda_j(y)\), which are nonnegative on \(K\) and
satisfy
\[
 w_j^y(e)=1,\qquad w_j^y(y)=\lambda_j(y),\qquad
 \sum_jw_j^y(z)=D_z\log h(e).                            \tag{4.1}
\]
For \(S=\sum_i v_i\), they also satisfy
\[
 \sum_j(w_j^y(S)-1)_+\le\sum_j(\lambda_j(S)-1)_+,
 \qquad t_+=\max(t,0).                                    \tag{4.2}
\]
Repeated eigenvalues are allowed.

\textbf{Proof.} For a Hermitian matrix \(Z\), write \(Z\succeq0\) and call it positive
semidefinite if \(v^*Zv\ge0\) for every complex vector \(v\), where
\(*\) denotes conjugate transpose. The notation \(Z\succeq Y\) means
\(Z-Y\succeq0\). We use the ternary hyperbolic determinantal
representation in \cite{LPR05}, equivalent to the real-zero form in \cite{HV07};
see also \cite[Proposition 1.2]{G04}. For real directions
\(y,z\) there are real symmetric \(n\)-by-\(n\) matrices \(Y,Z\) with
\[
 h(te+uy+vz)=\det(tI+uY+vZ).                              \tag{4.3}
\]
Their eigenvalues are the \(e\)-eigenvalues of \(y,z\); in particular
\(z\in K\) implies \(Z\succeq0\). This follows by applying the
three-variable theorem to the restriction on the left. There is a separate
representation for each pair; a representation of the full polynomial
by one matrix pencil is not assumed.

Fix \(y\), and let \(\lambda\) run through its distinct eigenvalues,
with multiplicities \(m_\lambda\). Equation (4.3) gives a unique
partial-fraction expansion
\[
 \frac{D_z h(te+y)}{h(te+y)}
 =\sum_\lambda\frac{\ell_\lambda(z)}{t+\lambda}.            \tag{4.4}
\]
Indeed the determinant derivative is
\(\operatorname{tr}((tI+Y)^{-1}Z)\). Thus the poles are simple and
\(\ell_\lambda(z)\ge0\) for \(z\in K\). Uniqueness in (4.4)
shows that these residues are linear functionals of \(z\), independently
of the representation chosen to prove positivity.

Give each of the \(m_\lambda\) labels the functional
\(w_j^y=\ell_\lambda/m_\lambda\). This gives (4.1).
For the pair \((y,S)\), these values at \(S\) are the diagonal entries
of a matrix with spectrum \(\lambda(S)\), averaged within equal-eigenvalue
blocks of \(Y\). A matrix is doubly stochastic if its entries are
nonnegative and every row and column sums to one.
Diagonal entries are doubly stochastic averages of
eigenvalues, as follows by squaring the entries of an orthogonal
eigenvector matrix. Averaging within blocks is again doubly stochastic.
Convexity of \(t\mapsto(t-1)_+\) gives (4.2).
This construction handles repeated eigenvalues without making choices
of differentiable eigenvalue branches. \(\square\)

\subsection{A capacity floor without an attaining point}

\textbf{Definition 4.2 (margin imbalance and capacity).} Whenever \(S\)
is interior, write
\(c_j=\lambda_j(S)>0\) and
\[
 e_r=\tfrac12\sum_i|r_i-1|,\quad
 e_c=\tfrac12\sum_j|c_j-1|,\quad E=e_r+e_c.
\]
For a nonzero homogeneous polynomial \(q\) of degree \(n\) in \(n\)
variables with nonnegative coefficients, define
\[
 \operatorname{Cap}(q)=\inf_{x_i>0}\frac{q(x)}{\prod_i x_i}.
\]

\textbf{Lemma 4.3 (capacity floor).} Let \(P\) be normalized admissible
with \(S\) interior. If \(E<1\), then
\[
 \operatorname{Cap}(q)\ge(1-E)^n,\qquad
 M\ge\gamma_n(1-E)^n.                                    \tag{4.5}
\]
The bound is uniform in the positive arguments of \(q\); it does not
require the capacity infimum to be attained.

\textbf{Proof.} For each fixed \(x>0\), use the functionals at
\(y=\sum_i x_iv_i\) to form \(a_{ij}=w_j^y(v_i)\ge0\).
Its row sums are \(r_i\), its column sums \(\sigma_j=w_j^y(S)\)
have total mass \(n\), and (4.2) bounds their positive surplus by
\(e_c\). Equation (4.1) also gives
\[
 q(x)=\prod_j\sum_i x_i a_{ij}.                           \tag{4.6}
\]
For row and column sets \(I,J\), rows in \(I\) carry at least
\(|I|-e_r\) mass, since
\(\sum_i(1-r_i)_+=e_r\), while (4.2) bounds the mass absorbed by
columns in \(J\) by \(|J|+e_c\).
If \(d=|I|-|J|\ge1\), then
\[
 \sum_{i\in I,j\notin J}a_{ij}
 \ge |I|-e_r-|J|-e_c=d-E\ge d(1-E).
\]
For \(d\le0\), the bound
\(\sum_{i\in I,j\notin J}a_{ij}\ge d(1-E)\) follows from nonnegativity.
If \(E<1\), give the usual network source-to-row and column-to-sink
capacities \(1-E\), and row-to-column capacities \(a_{ij}\). A cut
with rows \(I\) and columns \(J\) on the source side has capacity
\[
 (n-|I|+|J|)(1-E)+\sum_{i\in I,j\notin J}a_{ij}
 \ge n(1-E).
\]
Max-flow/min-cut therefore gives an array \(0\le b_{ij}\le a_{ij}\)
with every row and column sum \(1-E\), without an extra support
assumption. Applying weighted AM--GM to each column,
\[
 \sum_i x_i a_{ij}\ge(1-E)\prod_i x_i^{b_{ij}/(1-E)}.
\]
The row sums of \(b\) show that multiplying gives
\(q(x)\ge(1-E)^n\prod_i x_i\). Although the array depends on \(x\),
the bound is uniform. Taking the infimum proves the capacity bound
in (4.5).
The second inequality is Gurvits's theorem \cite[Corollary 2.5]{G08}:
\([x_1\cdots x_n]q\ge\gamma_n\operatorname{Cap}(q)\) for a
homogeneous nonnegative stable polynomial of degree \(n\) in \(n\)
variables. His right-half-plane convention agrees with ours by homogeneity,
using \(q(iz)=i^nq(z)\). The real specialization defining \(q\) is stable
or zero; \(C>0\) excludes zero. No capacity minimizer is used.
\(\square\)

\textbf{Corollary 4.4 (positivity at a minimizing polynomial).} If
\(n\ge4\) and \(P\) minimizes \(F_1\), then \(E<1\), \(M>0\),
\(M<\min(R,C)\), and the parameters \(a,b\) of Lemma 3.2 are positive.

\textbf{Proof.} Pinsker's inequality applied to the probability vectors
\((1/n)_i\) and \((r_i/n)_i\), with natural logarithms, gives
\(e_r^2\le-(n/2)\log R\). Their total variation distance is
\(e_r/n\) and their relative entropy in that order is
\(-\log R/n\). Applying the same argument to \((1/n)_j\) and
\((c_j/n)_j\) gives \(e_c^2\le-(n/2)\log C\). Since
\(RC\ge1-\Delta\),
\[
 E^2\le n[-\log(RC)]\le\frac{n\Delta}{1-\Delta}.            \tag{4.7}
\]
The last step uses \(-\log(1-t)\le t/(1-t)\). For \(n\ge4\),
\[
 \frac{n\gamma_n}{1-\gamma_n}\le\frac{12}{29}<1;
\]
the value at four is \(12/29\), and
\((n+1)\gamma_{n+1}/(n\gamma_n)=(n/(n+1))^{n-1}<1\), while
\(\gamma_n\) decreases. At this minimum, (4.5) therefore gives
\(M>0\). Also \(M\le\gamma_n<1-\gamma_n\le\min(R,C)\).
In particular \(a,b>0\). \(\square\)

This positivity makes the stationary identities quantitative. Section 5
uses them to estimate the same covariance from opposite sides.

\section{Two estimates for the same covariance}

Throughout Sections 5--6, let \(n\ge4\) and let \(P\) minimize \(F_1\).
Corollary 4.4 ensures \(M>0\) and \(a,b>0\).

\textbf{Definition 5.1 (deviation and covariance data).} Use the residues at
\(S\) and set \(w_{ij}=w_j^S(v_i)\), \(z_j=(c_j-1)/c_j\), and
\[
 B=\sum_i r_iu_i^2=\sum_i\frac{(r_i-1)^2}{r_i},\quad
 W=\sum_j c_jz_j^2,\quad E_2=\sum_i u_i^2,\quad
 T_k=\sum_i r_iu_i^k\quad(k=3,4).
\]
Thus \(B=0\) exactly when every anchor margin \(r_i=1\). Give an
exponent vector \(N\) the probability
\(\mathbb P(N=\nu)=[x^\nu]q/C\); write \(\mu=\mathbb E N\),
\(\mathcal K=\operatorname{Cov}(N)\), and \(g=\mu-\mathbf1\).
The quadratic form \(u^{\mathsf T}\mathcal Ku\) is estimated from
both sides below.

\subsection{The stationary square identity}

\textbf{Lemma 5.2 (stationary covariance upper bound).} We have
\(bB=aW\) and, with \(c_{\min}=\min_j c_j\),
\[
 u^{\mathsf T}\mathcal Ku\le\frac{(1-ab)B}{c_{\min}},\qquad
 1-ab=\frac MC(1+a).                                     \tag{5.1}
\]

\textbf{Proof.} The array \(w\) has row sums \(r_i\) and
column sums \(c_j\). From (3.1), (3.4), and (4.4),
\[
 \sum_j w_{ij}z_j=-br_iu_i,\qquad
 \sum_i w_{ij}u_i=-ac_jz_j.                               \tag{5.2}
\]
For the first equality, \(\sum_jw_{ij}/c_j=\mu_i\), so the left side
is \(r_i-\mu_i\). The second is obtained by applying \(w_j^S\) to
(3.1). This is valid because \(w_j^S\) is linear and nonnegative on
\(K\), so it vanishes on the lineality space \(K\cap(-K)\).
Multiplying (5.2) by \(u_i\) and \(z_j\), respectively, and summing
gives \(bB=aW\).

Differentiating
\(\log q(e^{t_1},\ldots,e^{t_n})\) yields
\[
 u^{\mathsf T}\mathcal Ku=\sum_i\mu_i u_i^2
       -H_S\left(\sum_i u_iv_i,\sum_i u_iv_i\right).
\]
Indeed, let \(y(\tau)=\sum_i e^{\tau u_i}v_i\). Then
\(u^{\mathsf T}\mathcal Ku\) is the second derivative of
\(\log h(y(\tau))\) at zero. Since
\(y'(0)=\sum_i u_iv_i\) and \(y''(0)=\sum_i u_i^2v_i\), the
chain rule gives the displayed formula. Here and below this \(u\) is
the specific vector from (3.1). By (3.1),
\(\sum_i u_iv_i=a(e-S)\) modulo lineality. Moreover,
\[
 h(S+\tau(e-S))=\prod_j(c_j+\tau(1-c_j)),\qquad
 H_S(e-S,e-S)=\sum_j\frac{(c_j-1)^2}{c_j^2}=\sum_jz_j^2.
\]
Thus the second term is \(a^2\sum_jz_j^2\). Expanding squares
and using (5.2) now gives
\[
 u^{\mathsf T}\mathcal Ku=\sum_{ij}\frac{w_{ij}}{c_j}(u_i+az_j)^2,
 \qquad
 \sum_{ij}w_{ij}(u_i+az_j)^2=(1-ab)B.                      \tag{5.3}
\]
Since \(c_j\ge c_{\min}\), the two identities in (5.3) give the
upper bound in (5.1); the expression for \(1-ab\) follows from the
definitions of \(a,b\). \(\square\)

\subsection{Replacement monomials and moment squares}

\textbf{Lemma 5.3 (replacement covariance lower bound).} If \(B>0\),
then, with \(r_{\max}=\max_i r_i\),
\[
 \frac n{r_{\max}}\le\frac{1+a}{c_{\min}}
          +[C(1+b^2)-M]\frac BM.                         \tag{5.4}
\]
This is a necessary condition for a nonuniform global minimizer.

\textbf{Proof.} The ordered count vectors \(\mathbf1-e_i+e_j\), \(i\ne j\), are
distinct, and their probabilities are \(A_{ij}/(2C)\). Retaining them
in the second moment about \(\mathbf1\), (3.5) gives
\[
 u^{\mathsf T}\mathcal Ku+(g\cdot u)^2
 \ge\sum_{i<j}\frac{(L_{ij})_++(L_{ji})_+}{2C}(u_i-u_j)^2.
                                                               \tag{5.5}
\]
We have
\[
 \sum_i r_iu_i=0,\quad \sum_i u_i=-B,\quad
 E_2=B-T_3,\quad g\cdot u=(1+b)B.
\]
Direct expansion, using \(\sum_i r_i=n\), gives
\[
 \sum_{i<j}(u_i-u_j)^2=nE_2-B^2,
 \qquad
 \sum_{i<j}r_ir_j(u_i-u_j)^4=nT_4+3B^2.                    \tag{5.6}
\]
Also \(nT_4\ge B^2\) by Cauchy--Schwarz. Since
\(L_{ij}+L_{ji}=2M+Rr_ir_j(u_i-u_j)^2\), using just this sum in
(5.5) and (5.6) gives
\[
 u^{\mathsf T}\mathcal Ku
 \ge\frac{M}{C}(nE_2-B^2)
   +\frac{R}{2C}(nT_4+3B^2)-(1+b)^2B^2.
\]
Here \((L_{ij})_++(L_{ji})_+\ge L_{ij}+L_{ji}\). Since
\(nT_4\ge B^2\) and \(2R/C=2b+2M/C\), this simplifies to
\[
 u^{\mathsf T}\mathcal Ku\ge\frac{nM}{C}E_2-(1+b^2-M/C)B^2.
\]
Combining with (5.1) and \(E_2\ge B/r_{\max}\), then dividing by
\(MB/C>0\), gives (5.4). \(\square\)

The coarse inequality (5.4) is enough for \(n\ge9\) and for small
deficits in the finite degrees. The middle deficit intervals need the
following retained positive terms.

\textbf{Lemma 5.4 (refined replacement bound).} Define
\[
 Q_{\rm sq}=\frac{nR}{2C}\sum_i r_i
       \left(u_i^2-\frac Bn-\frac MRu_i\right)^2,
\quad
 H=\frac1{2C}\sum_{i<j}[(-L_{ij})_++(-L_{ji})_+](u_i-u_j)^2.
\]
Both are nonnegative, and
\[
 u^{\mathsf T}\mathcal Ku\ge
 \frac{nM}{C}\left(1-\frac M{2R}\right)B
 -(1+b^2-M/C)B^2+Q_{\rm sq}+H.                           \tag{5.7}
\]
If \(\eta\ge0\) and \(r_i\le1+\eta\) for every \(i\), then, with
\(J_3=\sum_{i<j}\min(r_i,r_j)|u_i-u_j|^3\),
\[
 \begin{aligned}
 H&\ge\frac R{2C}J_3-\frac M{2C}(nE_2-B^2),\\
 J_3&\ge\kappa B^{3/2},\qquad
 \kappa^2=\frac{2n^2}{(n-1)(1+\eta)^2}.
 \end{aligned}                                             \tag{5.8}
\]

\textbf{Proof.} Expanding the square gives
\[
 \frac{2C}{nR}Q_{\rm sq}
 =T_4-\frac{B^2}{n}-2\frac MR T_3+\frac{M^2}{R^2}B.
\]
Substitution into the baseline of (5.5), using \(E_2=B-T_3\), yields
(5.7).
The square expansion above reorganizes the baseline terms from (5.5)
into \(Q_{\rm sq}\); \(H\) is the additional nonnegative term gained
by keeping the positive parts.

Suppose \(r_i\le1+\eta\). If \(r_i\le r_j\), then
\(-L_{ji}=Rr_i(u_j-u_i)-M\), while \(L_{ij}>0\). Hence the
first inequality in (5.8) follows from \(t_+\ge t\), even when its
right side is negative.
Now \(\min(r_i,r_j)\ge r_ir_j/(1+\eta)\), and
\[
 \sum_{i<j}r_ir_j(u_i-u_j)^2=nB,\qquad
 \sum_{i<j}r_ir_j\le n(n-1)/2.
\]
Weighted Jensen, or the monotonicity of power means, gives the second
inequality in (5.8).
\(\square\)

\subsection{The zero-variance case and equality}

\textbf{Proposition 5.5 (rigidity at zero variance).} If \(B=0\) at a
global minimizer of \(F_1\) with \(n\ge4\), then
\(F_1=\gamma_n\) and
\(P(s,x)=(s+\sum_i x_i/n)^n\).

\textbf{Proof.} If \(B=0\), all \(r_i=1\), and (3.1) gives \(e=S\) modulo
lineality because \(a>0\). Thus \(C=1\) and \(\mu_i=1\).
The function
\(t\mapsto\log q(e^{t_1},\ldots,e^{t_n})-\sum_i t_i\) is convex,
as a logarithm of a sum of exponentials minus a linear function. At zero
it has value and gradient zero. Therefore \(\operatorname{Cap}(q)=1\)
and \(M\ge\gamma_n\). Since we are at a minimum with value at most
\(\gamma_n\), equality holds.

Gurvits's equality theorem \cite[Theorem 5.7]{G08} states that positive-capacity
equality in the coefficient bound occurs exactly for
\(q=(\sum_i d_ix_i)^n\), with \(d_i>0\). The conditions
\(q(\mathbf1)=1\) and \(\partial_iq(\mathbf1)=1\) give \(d_i=1/n\).
Finally \(e=S\) modulo lineality implies
\(P(s,x)=q(x+s\mathbf1)\), proving the full anchored equality (1.2).
\(\square\)

\subsection{Remaining cases}

Proposition 5.5 settles the case \(B=0\). To prove Theorem 1.1 for
\(n\ge4\), it remains to rule out \(B>0\) at a global minimizer.
Section 6 does this by combining the necessary covariance conditions
with bounds derived solely from the deficit \(\Delta\).

\section{Excluding positive variance in every degree at least four}

There are three deficit ranges. A coarse covariance comparison excludes
small deficits, a refined comparison excludes the intervening intervals
in degrees four through seven, and the capacity floor excludes large
deficits. The same coarse comparison covers all deficits for \(n\ge9\).

\subsection{Scalar bounds and a margin refinement}

\textbf{Lemma 6.1 (deficit-to-margin bounds).} Let \(n\ge4\) and let
\(P\) minimize \(F_1\). Suppose \(\Delta\le d\le\gamma_n\).
Choose \(0\le e_0<1\) with \(e_0^2\ge nd/(1-d)\), and put
\[
 q_0=1-d,\qquad
 \rho=\frac{q_0(q_0-\gamma_n)}{1-\gamma_n}>0,
 \qquad
 \mathcal B(t)=\frac{2(3-2t)d}{3(1-t)(1+\rho)q_0}.
                                                               \tag{6.1}
\]
Then
\(E\le e_0\) and \(a/b,b/a\ge\rho\). If every deviation
\(|r_i-1|,|c_j-1|\) is at most \(\eta\le e_0\), then
\(B,W\le\mathcal B(\eta)\). The choice \(\eta=e_0\) is always valid;
a smaller \(\eta\) is certified by
\[
 0\le\eta\le e_0,\qquad
 \frac{\eta^2}{1+\eta}\ge\frac{n-1}{n}\mathcal B(e_0).       \tag{6.2}
\]

\textbf{Proof.} Equation (4.7) gives \(E\le e_0\). Both \(a/b\) and
\(b/a\) are at least \(\rho\). Indeed,
\(M\le\gamma_n<1-\gamma_n\le q_0\le\min(R,C)\le1\), so the
denominators below are positive and \(\rho>0\). For example,
\[
 \frac ab=\frac{C(C-M)}{R(R-M)}
 \ge\frac{q_0(q_0-M)}{1-M}
 \ge\frac{q_0(q_0-\gamma_n)}{1-\gamma_n}.
\]
The last fraction before the inequality decreases with \(M\le\gamma_n\).

For \(|t|\le\eta<1\), Jensen applied to
\(t-\log(1+t)=t^2\int_0^1 s/(1+st)\,ds\) gives
\[
 t-\log(1+t)\ge\frac{3t^2}{2(3+2t)}
 \ge\frac{3(1-\eta)}{2(3-2\eta)}\frac{t^2}{1+t}.            \tag{6.3}
\]
In the first step the probability density is \(2s\), of mean \(2/3\);
in the second, \((1+t)/(3+2t)\) is increasing. Put
\(k_\eta=3(1-\eta)/[2(3-2\eta)]\). Since \(bB=aW\) and both
\(a/b,b/a\ge\rho\), we have
\(B+W\ge(1+\rho)\max(B,W)\). Summing (6.3) over the deviations,
whose sums vanish, gives
\[
 \begin{split}
 \frac d{q_0}&\ge-\log(RC)\\
 &=\sum_i[(r_i-1)-\log r_i]
   +\sum_j[(c_j-1)-\log c_j]\\
 &\ge k_\eta(B+W)
 \ge k_\eta(1+\rho)\max(B,W).
 \end{split}
\]
Thus \(B,W\le\mathcal B(\eta)\).

To verify the refinement, let \(\theta\) be the largest absolute deviation in either
margin. For the margin containing it, zero sum and Cauchy--Schwarz give
sum of squared deviations at least \(n\theta^2/(n-1)\). Each reciprocal
margin is at least \(1/(1+\theta)\), so
\(\theta^2/(1+\theta)\le(n-1)\max(B,W)/n\).
The left side increases with \(\theta\ge0\), proving (6.2).
\(\square\)

\textbf{Corollary 6.2 (small-deficit exclusion).} Under the hypotheses of
Lemma 6.1, choose a certified \(\eta\) and set
\(m=\gamma_n(1-e_0)^n\), \(A=(1-m)/q_0\), and
\[
 Q:=\frac n{1+\eta}-\frac{1+A}{1-\eta}
        -\frac{(1+A^2-m)\mathcal B(\eta)}m.                \tag{6.4}
\]
If \(Q>0\), there is no global minimizer with
\(B>0\) and \(\Delta\in[0,d]\).

\textbf{Proof.} The capacity floor gives \(M\ge m\); also
\(a,b\le A\), \(r_{\max}\le1+\eta\), and
\(c_{\min}\ge1-\eta\). Lemma 5.3 then requires \(Q\le0\),
a contradiction. \(\square\)

\subsection{A stronger comparison on a middle interval}

Fix \(n\ge4\) and \(0<d_0\le d_1<\gamma_n\), and choose
\(e_0,\eta\) certified by Lemma 6.1 at \(d=d_1\). Use
\(q_0,\rho,\mathcal B\) from (6.1) with \(d=d_1\), and
\(\kappa\) from (5.8). Put \(m_*=\gamma_n-d_0\) and
\[
 L=\frac{2(1-\eta)d_0\rho}{(1+\eta)(1+\rho)},
 \qquad U=\mathcal B(\eta).                              \tag{6.5}
\]
Define the rational constants
\[
 \begin{split}
 T_*&=\frac{1+q_0^{-1}+n/2}{1-\eta}-n+\frac{nm_*}{2q_0},\\
 A_*&=\frac{2m_*}{q_0}(T_*)_+,
 \qquad D_*=\frac{2(1+q_0^{-2})}{q_0},
 \end{split}                                               \tag{6.6}
\]
and the polynomial
\[
 \mathcal P(t)=\kappa^2t-(A_*+D_*t)^2.                    \tag{6.7}
\]

\textbf{Lemma 6.3 (middle-interval exclusion).} If \(0<L\le U\) and
\(\mathcal P(L),\mathcal P(U)>0\), there is no global minimizer
with \(B>0\) and \(\Delta\in[d_0,d_1]\).

\textbf{Proof.} Suppose such a minimizer exists. The elementary upper bound
\[
 t-\log(1+t)\le\frac{1+\eta}{2(1-\eta)}\frac{t^2}{1+t}
 \quad(|t|\le\eta)
\]
follows from the same integral formula. Since
\(-\log(RC)\ge(1-R)+(1-C)=\Delta\), and \(W/B\le1/\rho\),
we obtain \(L\le B\le U\). Also \(M\le m_*\).
Combining (5.1), (5.7), and
both bounds in (5.8), dropping \(Q_{\rm sq}\), and dividing by
\(B>0\), gives
\[
 \begin{split}
 \kappa\sqrt B\le{}&\frac{2M}{R}
 \left(\frac{1+a}{c_{\min}}-n+\frac{nM}{2R}
                       +\frac n2\frac{E_2}{B}\right)\\
 &+\frac{2C}{R}\left(1+b^2-\frac{3M}{2C}\right)B.
 \end{split}                                               \tag{6.8}
\]
Using \(E_2/B\le1/(1-\eta)\), the bracket in (6.8) is at most
\(T_*\). If it is negative, its
contribution is at most zero; otherwise \(M/R\le m_*/q_0\) applies.
This explains the positive part in \(A_*\). Dropping the favorable
negative term in the second line proves
\(\kappa\sqrt B\le A_*+D_*B\).
Both sides are nonnegative, so
\(\mathcal P(B)\le0\).
The polynomial \(\mathcal P\) is concave. Strict positivity at both
endpoints \(L,U\) therefore excludes the whole closed interval,
contradicting \(\mathcal P(B)\le0\). \(\square\)

\subsection{Complete rational comparisons for degrees four through eight}

\textbf{Proposition 6.4 (finite-degree exclusion).} For each
\(4\le n\le8\), no global minimizer of \(F_1\) has \(B>0\).

\textbf{Proof.} Lemma 2.6 restricts a global minimizer to
\(0\le\Delta\le\gamma_n\). The small-deficit rows in Table B.1 satisfy
\(Q>1/10\), so Corollary 6.2 excludes the first deficit interval
in each degree. The middle-interval rows in Table B.2 satisfy
\(0<L\le U\) and \(\mathcal P(L),\mathcal P(U)>1/40\),
so Lemma 6.3 excludes their closed intervals.

For an upper interval beginning at \(d\), choose \(e_0\) so that
\[
 e_0^2\ge\frac{n\gamma_n}{1-\gamma_n},\qquad
 \gamma_n(1-e_0)^n+d-\gamma_n>0.                           \tag{6.9}
\]
Then (4.7) and Lemma 4.3 give
\(M+\Delta\ge\gamma_n(1-e_0)^n+d>\gamma_n\),
contrary to minimality. Table B.3 verifies (6.9). The intervals
in Tables B.1--B.3 meet at their endpoints and cover
\([0,\gamma_n]\) in each degree: degrees four through seven
use all three types, while degree eight needs no middle interval.
Every table entry and comparison is exact rational arithmetic, with
the verification procedure in Appendix B. \(\square\)

\subsection{One comparison for every degree at least nine}

\textbf{Proposition 6.5 (high-degree exclusion).} For every \(n\ge9\),
no global minimizer of \(F_1\) has \(B>0\).

\textbf{Proof.} Take \(d=\gamma_n\) and \(e_0=\eta=9/(10n)\). The identities and
base comparison
\[
 \frac{(n+1)^3\gamma_{n+1}}{n^3\gamma_n}
   =\left(\frac n{n+1}\right)^{n-3}<1,\qquad
 \frac{9^3\gamma_9}{1-\gamma_9}<\frac{81}{100}
\]
show that \(e_0^2\ge n\gamma_n/(1-\gamma_n)\) for all \(n\ge9\).
Put \(q_*=999/1000\), \(c_*=(9/10)^9\). Then
\(1-\gamma_n\ge q_*\), \(\eta\le1/10\), and
\((1-9/(10n))^n\ge c_*\). For the last assertion, the logarithmic
derivative of \((1-9/(10x))^x\) is
\(\log(1-t)+t/(1-t)>0\), \(t=9/(10x)\); this expression vanishes
at zero and has derivative \(t/(1-t)^2>0\).

Here \(\rho=1-2\gamma_n\), so (6.1) gives
\[
 \mathcal B(\eta)\le\frac{28\gamma_n}{27q_*^2},\qquad
 m\ge c_*\gamma_n,\qquad A\le q_*^{-1}.
\]
In (6.4), discard the favorable term \(+\mathcal B(\eta)\) and
bound the remaining terms to obtain
\[
 \begin{split}
 Q&\ge\frac{90}{11}-\frac{10}{9}(1+q_*^{-1})
             -\frac{28(1+q_*^{-2})}{27q_*^2c_*}\\
  &=\frac{67483666532717526796900}{114604319615238920953233}
    >\frac12.
 \end{split}                                               \tag{6.10}
\]
For example, \((3-2\eta)/(3(1-\eta))\le28/27\) gives the variance
bound, and \(n/(1+\eta)\ge90/11\). This is an analytic proof for
the infinite range, using only rational base comparisons. By
Corollary 6.2, \(Q>0\) excludes \(B>0\). \(\square\)

\textbf{Corollary 6.6 (Theorem 1.1 in degrees at least four).} For
\(n\ge4\), every normalized admissible polynomial satisfies (1.1),
with equality if and only if (1.2) holds.

\textbf{Proof.} By Propositions 6.4--6.5, every global minimizer has
\(B=0\). Proposition 5.5 identifies that minimizer and its value.
Every equality polynomial is itself a global minimizer. The variations
used above permit boundary input directions. \(\square\)

\section{Degree two}

\textbf{Proposition 7.1 (Theorem 1.1 in degree two).} Every normalized
admissible quadratic satisfies (1.1), with equality if and only if
(1.2) holds.

\textbf{Proof.} Write
\[
 P(s,x,y)=s^2+s(ax+by)+cx^2+dxy+ey^2,
 \qquad a+b=2,\quad a,b,c,d,e\ge0.
\]
Section 2 shows that \(P\) is hyperbolic with respect to
\(e=(1,0,0)\); hence \(s\mapsto P(s,x,y)\) is real-rooted for every
real \(x,y\), including the three specializations used below.
Real-rootedness of \(P(s,1,0)\) and \(P(s,0,1)\) gives
\(c\le a^2/4\) and \(e\le b^2/4\). As
\(M=d,R=ab,C=c+d+e\),
\[
 M+2-R-C-\tfrac12
 =\frac{(a-b)^2}{8}+(a^2/4-c)+(b^2/4-e)\ge0.
\]
Equality forces \(a=b=1,c=e=1/4\). The bound \(C\le1\) gives
\(d\le1/2\), whereas real-rootedness of
\(P(s,1,-1)=s^2+1/2-d\) gives \(d\ge1/2\).
Thus \(d=1/2\) and \(P=(s+(x+y)/2)^2\), as required.
\(\square\)

\section{Degree three and completion of the proof}

The cubic proof first treats matrices and then uses the anchor identity
to reduce a minimizing stable polynomial to that case. We prove the
slightly stronger coefficient \(\alpha=32/45\), because its strict
improvement over one makes equality transparent.
Lemma 8.1 handles diagonal boundary matrices; Lemma 8.2 reduces
singular matrix inputs to them; Proposition 8.3 covers all matrix
triples. Proposition 8.4 then transfers the result to stable cubics.

\subsection{The diagonal boundary inequality}

For a nonnegative \(3\)-by-\(3\) matrix \(A\), let \(R_A,C_A\) be
the products of its row and column sums and let \(p_A=\operatorname{per}A\).

\textbf{Lemma 8.1 (diagonal boundary inequality).} If a nonnegative
\(3\)-by-\(3\) matrix \(A\) has total sum three and at least one zero
entry, then
\[
 R_A+C_A-\tfrac54p_A\le27/16.                              \tag{8.1}
\]
For \(\alpha=32/45\), it follows that
\(p_A+\alpha(2-R_A-C_A)\ge2/9\).

\textbf{Proof.} Appendix A proves (8.1). Consequently
\[
 \alpha(R_A+C_A)-p_A\le6/5-p_A/9\le6/5
                 =2\alpha-2/9.                           \tag{8.2}
\]
Equation (8.2) settles the case of a nonnegative \(3\)-by-\(3\)
matrix with a zero entry. Section 8.2 reduces singular matrix triples
to this case. \(\square\)

\subsection{Reduction of singular matrix inputs}

For Hermitian positive semidefinite matrices \(X_1,X_2,X_3\) with
total trace three, use
\[
 S=\sum_iX_i,\quad M=[x_1x_2x_3]\det\sum_i x_iX_i,\quad
 R=\prod_i\operatorname{tr}X_i,\quad C=\det\sum_iX_i,
 \qquad \Delta=2-R-C.
\]

\textbf{Lemma 8.2 (singular matrix reduction).} Let
\(X_1,X_2,X_3\) be Hermitian positive semidefinite matrices of order
three with total trace three, and suppose at least one is singular.
For every \(\alpha\ge1/2\), the value
\(F_\alpha=M+\alpha(2-R-C)\) is at least that of a tuple of
diagonal positive semidefinite matrices with the same total trace three
and a zero diagonal entry.
In particular,
\(F_{32/45}\ge2/9\).

\textbf{Proof.} Suppose \(X_1\) is singular. Choose an orthonormal basis whose last
vector lies in \(\ker X_1\). In this basis, write
\[
 X_1=\begin{pmatrix}A&0\\0&0\end{pmatrix},\quad
 X_2=\begin{pmatrix}B&u\\u^*&b\end{pmatrix},\quad
 X_3=\begin{pmatrix}E&v\\v^*&c\end{pmatrix}.
\]
The upper blocks are positive semidefinite of order two. Replace
\(u,v\) by zero, denoting the resulting quantities by a superscript zero.
The inputs remain positive semidefinite and \(R\) is unchanged.
Let \(J=\operatorname{adj}A\), where \(\operatorname{adj}\) is the
classical adjugate. Block expansion gives
\[
 M-M^0=-2\operatorname{Re}(u^*Jv),\qquad
 C^0-C=(u+v)^*\operatorname{adj}(A+B+E)(u+v).
\]
For order two, \(\operatorname{adj}T=(\operatorname{tr}T)I-T\) is
linear and preserves positive semidefiniteness. Thus
\(\operatorname{adj}(A+B+E)\succeq J\succeq0\), and
\[
 2\operatorname{Re}(u^*Jv)
 \le\tfrac12(u+v)^*J(u+v)
 \le\tfrac12(C^0-C).
\]
It follows that \(F_\alpha=M+\alpha(2-R-C)\ge F_\alpha^0\) for
\(\alpha\ge1/2\).

Next diagonalize \(A\) and remove the off-diagonal entries of \(B,E\)
in that basis. For the already block-diagonal tuple,
\[
 M=b\,[\operatorname{tr}A\operatorname{tr}E-\operatorname{tr}(AE)]
   +c\,[\operatorname{tr}A\operatorname{tr}B-\operatorname{tr}(AB)].
\]
This expression and all traces are unchanged. Hadamard's determinant
inequality increases \(\det(A+B+E)\), hence increases
\(C=(b+c)\det(A+B+E)\). Therefore the second replacement also
does not increase \(F_\alpha\). The resulting diagonal tuple has a
zero entry and is covered by Lemma 8.1. \(\square\)

\subsection{Positive definite minima}

\textbf{Proposition 8.3 (cubic matrix inequality and equality).} For any
Hermitian positive semidefinite triple of order three with total trace
three,
\[
 M+(32/45)\Delta\ge2/9.                                   \tag{8.3}
\]
If \(M+\Delta=2/9\), then every input is \(I/3\).

\textbf{Proof.} Set \(\alpha=32/45\). The matrix domain of total trace three is
compact. Consider a global maximum of \(G_\alpha=\alpha(R+C)-M\).
If some input is singular, Lemma 8.2 gives \(F_\alpha\ge2/9\),
equivalently \(G_\alpha\le2\alpha-2/9\). Otherwise every input is positive
definite. For a pair \(A+H,A-H\), with the third input fixed, the sum
and hence \(C\) are fixed, while the trace product and the symmetric
mixed derivative are quadratic and even in \(t\). Therefore
\[
 G_\alpha(A+tH,A-tH,X_3)=K-t^2Q(H)
\]
for a constant \(K\) and a real number \(Q(H)\). Since \(t=1\) is
an interior feasible point, differentiation at a maximum gives \(Q(H)=0\).
Replacing the pair by its average thus preserves the global maximum and
positive definiteness.

Repeatedly average the three pairs cyclically. To justify convergence,
let \(\bar X=(X_1+X_2+X_3)/3\), which is fixed, and consider
\(V=\sum_i\|X_i-\bar X\|_F^2\), where
\(\|H\|_F^2=\operatorname{tr}(H^*H)\).
Averaging a pair decreases \(V\) by half the squared norm of its
difference. Each full cycle is a linear map on the finite-dimensional
space of triples with sum zero, and strictly decreases its squared norm
away from zero: equality throughout a cycle would force all pairs equal.
Compactness of the unit sphere gives a contraction factor strictly below
one. Thus the iterates converge to \(X_i=S/3\). Every iterate is a global
maximizer, so the limit is also a global maximizer by continuity of
\(G_\alpha\).

At the limit, \(R=1\), \(M=(2/9)C\), and \(C\le1\), so
\(G_\alpha=\alpha+(\alpha-2/9)C\le2\alpha-2/9\).
Together with the singular case, this proves (8.3)
for every Hermitian positive semidefinite triple.
If \(M+\Delta=2/9\), (8.3) forces \(\Delta=0\), hence each trace
is one and \(S=I\). The determinant polynomial
\(q(x)=\det\sum_i x_iX_i\) is stable: when every \(x_i\) is in the
upper half-plane, the imaginary part of \(\sum_i x_iX_i\) is positive
definite because \(S=I\). Its coefficients are nonnegative by
decomposing each \(X_i\) into rank-one matrices and expanding with
Cauchy--Binet. It satisfies \(q(\mathbf1)=\partial_iq(\mathbf1)=1\).
The log-sum-exp convexity argument in the proof of Proposition 5.5
gives capacity one, so
\cite[Theorem 5.7]{G08} gives
\(\det\sum_i x_iX_i=(\sum_i x_i/3)^3\).
In particular \(\det X_i=1/27\) and \(\operatorname{tr}X_i=1\).
Equality in eigenvalue AM--GM forces every \(X_i=I/3\).
\(\square\)

\subsection{Reduction of a stable cubic at its minimum}

\textbf{Proposition 8.4 (stable cubic reduction).} Every normalized
admissible cubic satisfies \(F_{32/45}\ge2/9\). Moreover, each
global minimizer of \(F_{32/45}\) has a representation
\(P(s,x)=\det(sI+\sum_i x_iX_i)\) with \(X_i\succeq0\) and
\(\sum_i\operatorname{tr}X_i=3\).

\textbf{Proof.} Minimize \(F_\alpha\) in the polynomial class with \(n=3\) and
\(\alpha=32/45>\gamma_3\). Lemmas 2.3, 2.6, and 3.1 apply without
requiring \(M>0\). With \(\theta_i=1+u_i/a_\alpha\), (3.1) gives
\[
 P(s,x)=q(x+s\theta).
\]
By (3.1), \(e-\sum_i\theta_i v_i\) lies in the lineality space of
\(h\). Hence, for every real \(t\) and \(x\),
\[
 q(t\theta+x)=h\left(te+\sum_i x_iv_i\right).
\]
The right side is real-rooted as a polynomial in \(t\), and
\(q(\theta)=h(e)=1\). Thus the homogeneous ternary cubic \(q\) is
hyperbolic in direction \(\theta\). Apply the ternary representation theorem
after a real invertible change of coordinates taking that direction to
the first coordinate. We obtain real symmetric matrices \(X_i\) with
\[
 q(x)=\det\sum_i x_iX_i,\qquad \sum_i\theta_iX_i=I.
\]
For each \(i\),
\(\det(tI+X_i)=q(t\theta+e_i)=h(te+v_i)\), so all eigenvalues
of \(X_i\) are nonnegative. Also \(\operatorname{tr}X_i=r_i\).
Thus the entire anchored polynomial at the minimum is
\(\det(sI+\sum_i x_iX_i)\), with total trace three, and (8.3)
applies. Therefore \(F_{32/45}\ge2/9\) at the global minimum and
hence for every admissible stable cubic.
\(\square\)

The coefficient in (8.3) is sharp already for products of linear forms:
the matrix with rows \((3/4,0,0),(3/4,0,0),(0,3/4,3/4)\)
has permanent zero, \(R=C=27/32\), and \(\Delta=5/16\).

\subsection{Proof of Theorem 1.1}

Lemma 2.3 proves \(\Delta\ge0\) for \(n\ge2\); in degree one,
Section 2 gives \(P(s,x)=s+x\) and \(\Delta=0\).
Proposition 7.1 settles degree two, and Corollary 6.6 settles
every degree at least four.

For \(n=3\), Proposition 8.4 gives
\(F_{32/45}\ge\gamma_3=2/9\). Since \(\Delta\ge0\),
\[
 F_1=F_{32/45}+\frac{13}{45}\Delta\ge\gamma_3.
\]
Equality forces \(\Delta=0\) and \(F_{32/45}=\gamma_3\).
An equality polynomial is therefore itself a global minimum of
\(F_{32/45}\) and has the matrix representation of Proposition 8.4.
For its triple, \(M+\Delta=\gamma_3\), so Proposition 8.3 forces
\(X_i=I/3\), hence (1.2).
The polynomial (1.2) attains equality in every degree, completing
the proof. \(\square\)

\section{Matrix and combinatorial consequences}

\subsection{Hermitian mixed discriminants and the matrix inequality}

For Hermitian positive semidefinite matrices \(X_1,\ldots,X_n\) of
order \(n\) with \(\sum_i\operatorname{tr}X_i=n\), set
\(S=\sum_iX_i\) and put
\[
 M=[x_1\cdots x_n]\det\sum_i x_iX_i,
 \quad R=\prod_i\operatorname{tr}X_i,
 \quad C=\det\sum_iX_i.
\]
This is the unnormalized mixed discriminant: the mixed discriminant of
\(n\) copies of \(I\) is \(n!\). The polynomial
\(\det(sI+\sum_i x_iX_i)\) is real stable because its matrix
imaginary part is positive definite when all scalar imaginary parts are
positive. Its coefficients are real and nonnegative, as is seen by
decomposing each positive semidefinite matrix into rank-one matrices and
expanding by Cauchy--Binet. Its anchor derivatives are the traces.
Theorem 1.1 therefore gives the normalized inequality
\[
 M+2-R-C\ge\gamma_n.                                       \tag{9.1}
\]
When \(S=I\) and every \(\operatorname{tr}X_i=1\), this reduces to
\(M\ge\gamma_n\), the mixed-discriminant bound conjectured by Bapat
\cite{B89} and proved by Gurvits \cite{G06}. The deficit terms in (9.1) give its
extension to arbitrary normalized positive semidefinite tuples.
Equality holds exactly when \(X_i=I/n\): restricting equality of the
marked-variable polynomial to \(s,x_i\) makes every eigenvalue of
\(X_i\) equal to \(1/n\). For arbitrary positive total trace
\(T=\sum_i\operatorname{tr}X_i\), the scale-free form, obtained by
applying (9.1) to \(nX_i/T\), is
\[
 M+(2-\gamma_n)(T/n)^n\ge R+C,
\]
with equality exactly when \(X_i=(T/n^2)I\). Here \(M,R,C\) retain
the definitions above for the unscaled matrices.

Taking \(X_i=\operatorname{diag}(a_{i1},\ldots,a_{in})\) gives
the two matrix inequalities in the introduction: \(M\) is the
permanent, \(R\) the product of row sums, and \(C\) the product of
column sums.

\subsection{The elementary symmetric hierarchy}

Let \(n\ge1\), and let \(X_1,\ldots,X_n\) be Hermitian positive
semidefinite matrices of order \(n\) with
\(\sum_i\operatorname{tr}X_i=n\). For a Hermitian matrix \(B\) of
order \(n\), define
\[
 E_k(B)=[t^{n-k}]\det(tI+B),\qquad 0\le k\le n.
\]
Thus \(E_k\) is the sum of principal minors of order \(k\), or the
elementary symmetric function of its eigenvalues. Let \(S=\sum_iX_i\),
\(r_i=\operatorname{tr}X_i\), and \(L(x)=\sum_i x_i/n\).
When \(n=1\), \(X_1=I\) and \(E_1(X_1)=1\), so the sole case is
trivial. For \(k=1\), \(E_1(B)=\operatorname{tr}B\), and the resulting
inequality is the AM--GM bound
\(\prod_i(1+(r_i-1)/n)\le1\). Equality holds when every \(r_i=1\),
even if the \(X_i\) are not uniform. Henceforth assume
\(2\le k\le n\), and form
\[
 H_{k,X}(s,x)=\frac{E_k(sI+\sum_i x_iX_i)}{\binom nk}
                  (s+L(x))^{n-k}.                        \tag{9.2}
\]
The first factor is stable: differentiate
\(\det((t+s)I+\sum_i x_iX_i)\) exactly \(n-k\) times in \(t\),
divide by \((n-k)!\), and set \(t=0\). Differentiation and real
specialization preserve stability or zero \cite{BBL09}; the nonzero \(s^k\)
coefficient excludes zero here. Coefficients are nonnegative by the
same rank-one expansion. Multiplication by the second factor preserves
these properties.

The anchor value in (9.2) is one, and its derivatives are
\[
 \rho_i=1+\frac{k}{n}(r_i-1),\qquad \sum_i\rho_i=n.
\]
This follows from \(D E_k(I)[Y]=\binom{n-1}{k-1}\operatorname{tr}Y\).
Let \(\Sigma_k(X)\) be the sum of the coefficients of all square-free
degree-\(k\) monomials in \(E_k(\sum_i x_iX_i)\). Then
\[
 M_k=\frac{(n-k)!\,\Sigma_k(X)}{n^{n-k}\binom nk},\quad
 R_k=\prod_i\rho_i,\quad C_k=\frac{E_k(S)}{\binom nk}.
\]
The coefficient formula holds because each square-free monomial must be
completed by its complementary variables from \(L^{n-k}\), whose
coefficient is \((n-k)!/n^{n-k}\). Theorem 1.1 gives
\[
 M_k+2-R_k-C_k\ge\gamma_n.                               \tag{9.3}
\]
Here \(R_k\) and \(C_k\) are exactly the quantities \(R\) and \(C\)
for the lifted polynomial \(H_{k,X}\). For arbitrary
\(T=\sum_i\operatorname{tr}X_i>0\), write \(t=T/n\). Applying (9.3)
to \(X_i/t\) gives the scale-free form
\[
 M_k+(2-\gamma_n)t^k\ge
 t^k\prod_i\left(1+\frac{k}{n}
       \left(\frac{\operatorname{tr}X_i}{t}-1\right)\right)
 +\frac{E_k(S)}{\binom nk},
\]
where \(M_k\) and \(S\) are computed from the unscaled \(X_i\).
For the normalized tuple \(X_i/t\), its \(R_k\) is the product in
this display and its \(C_k=E_k(S)/(\binom nk\,t^k)\).
Equality holds exactly when \(X_i=(t/n)I\).

For the normalized inequality, equality forces \(X_i=I/n\). To check
this without losing matrix information, cancel \((s+L)^{n-k}\)
from the polynomial equality in
(9.2). The coefficient of \(s^{k-1}x_i\) gives
\(\operatorname{tr}X_i=1\); the coefficient of \(s^{k-2}x_i^2\)
then gives
\(E_2(X_i)=(n-1)/(2n)\). Since
\(2E_2(X_i)=(\operatorname{tr}X_i)^2-\operatorname{tr}(X_i^2)\),
we obtain \(\operatorname{tr}(X_i^2)=1/n\).
Cauchy--Schwarz for the real eigenvalues forces \(X_i=I/n\).
The converse follows by substitution.

On the balanced slice \(S=I,r_i=1\), both \(R_k\) and \(C_k\)
equal one, so (9.3) becomes
\[
 \Sigma_k(X)\ge\frac{k!\binom nk^2}{n^k},                 \tag{9.4}
\]
again with uniform-only equality for \(2\le k\le n\).
This balanced Hermitian bound follows from Gurvits's stable-polynomial
coefficient theorem \cite{G08}. Its diagonal specialization is the
subpermanent bound conjectured by Tverberg \cite{T63} and proved by
Friedland \cite{F82}. The deficit terms in (9.3) extend these balanced
statements to arbitrary normalized tuples.

For \(y=(y_1,\ldots,y_n)\), write
\(e_k(y)=\sum_{|J|=k}\prod_{j\in J}y_j\). Now let
\(A=(a_{ij})\) be a nonnegative \(n\)-by-\(n\) matrix with
\(\sum_{i,j}a_{ij}=n\), and take
\(X_i=\operatorname{diag}(a_{i1},\ldots,a_{in})\). Then
\[
 E_k\!\left(\sum_i x_iX_i\right)=e_k(A^{\mathsf T}x),\qquad
 \Sigma_k(X)=\sum_{|I|=|J|=k}\operatorname{per}A[I,J],
\]
where \(A[I,J]\) is the submatrix with row set \(I\) and column set
\(J\).

Let \(r_i=\sum_j a_{ij}\) and \(c_j=\sum_i a_{ij}\) be the row
and column sums. For these diagonal inputs,
\[
 R_k=\prod_i\left(1+\frac{k}{n}(r_i-1)\right),\qquad
 C_k=\frac{e_k(c_1,\ldots,c_n)}{\binom nk}.
\]
Thus (9.3) gives the subpermanent inequality
\[
 \frac{(n-k)!}{n^{n-k}\binom nk}
 \sum_{|I|=|J|=k}\operatorname{per}A[I,J]
 +2-R_k-C_k\ge\gamma_n.
\]
At \(k=n\), this is Dittert's matrix inequality from Section 1,
obtained here through Theorem 1.1.

\subsection{Fixed-size stable measures, matroid bases, and spanning trees}

Let \(E\) be a finite set and let \(\mu\) be a probability measure on
its \(n\)-element subsets, where \(n\ge1\). Say that \(\mu\) is
\textbf{strongly Rayleigh} if its generating polynomial
\(f(z)=\sum_{B\subseteq E}\mu(B)\prod_{e\in B}z_e\) is real stable;
this terminology and its examples are discussed in \cite{BBL09}. Partition
\(E=E_1\sqcup\cdots\sqcup E_n\), and write
\(N_i(B)=|B\cap E_i|\). Identifying all variables \(z_e\) with
\(x_i\) for \(e\in E_i\) gives the stable polynomial
\(g(x)=\mathbb E_\mu\prod_i x_i^{N_i}\), homogeneous of degree
\(n\), with \(g(\mathbf1)=1\): when all \(x_i\) lie in the upper
half-plane, so do all identified \(z_e\). Here the square-free coefficient
\(M=\Pr_\mu(N_1=\cdots=N_n=1)\), while
\(R=\prod_i\mathbb E_\mu N_i\) and \(C=g(\mathbf1)=1\).
The normalized inequality of Corollary 1.2 reads
\[
 M+2-R-C
 =\Pr_\mu(N_1=\cdots=N_n=1)+1-\prod_{i=1}^n\mathbb E_\mu N_i
 \ge\gamma_n.                                             \tag{9.5}
\]
In particular, if every class has expected occupancy one, the
probability of selecting one element from every class is at least
\(\gamma_n\). Equality in (9.5) holds exactly when
\(g(x)=(\sum_i x_i/n)^n\).

For unnormalized stable weights \(w_B\) of positive sum
\(W=\sum_Bw_B\), let \(U\) be the total weight of sets with one
element in each class and \(D_i=\sum_Bw_BN_i(B)\). The scale-free
form of (9.5) is
\[
 U+(1-\gamma_n)W\ge\frac{\prod_iD_i}{W^{n-1}}.
\]
After division by \(W\), its \(R\) and \(C\) are
\(\prod_iD_i/W^n\) and \(1\), respectively.

One explicit family is a fixed-size determinantal measure. Let \(V\)
be a complex \(n\)-by-\(|E|\) matrix of full row rank, and set
\(\mu(B)=|\det V_B|^2/\det(VV^*)\) for \(|B|=n\). Cauchy--Binet
normalizes these weights, while
\(f(z)=\det(V\operatorname{diag}(z_e)V^*)/\det(VV^*)\)
is stable by the positive semidefinite pencil argument of Section 9.1.
For a partition into \(n\) classes, \(C=1\) and
\[
 R=\prod_i\operatorname{tr}
 \left((VV^*)^{-1}V_{E_i}V_{E_i}^*\right),
\]
where \(V_{E_i}\) is the submatrix of columns indexed by \(E_i\).
Thus (9.5) applies to the number of selected points in those classes.

For a connected graph on \(n+1\) vertices with positive edge weights,
take \(\mu\) to be the weighted spanning-tree measure and partition the
edges into \(n\) colors. The matrix-tree determinant gives its stable
generating polynomial \cite{COSW04}, so (9.5) bounds the probability of a
rainbow spanning tree. Here \(R\) is the product of the expected
numbers of edges in the respective colors, and \(C=1\).
The same conclusion holds for weighted bases of any rank-\(n\) matroid
whose basis-generating polynomial is stable: positive weights preserve
stability. For these bases, \(R\) is the product of expected class
occupancies and \(C=1\). Known examples include uniform and regular matroids
\cite{COSW04} and the Vámos cube \cite{WW09}. The qualification is needed:
not every matroid has a stable basis-generating polynomial \cite{COSW04}.

\appendix
\section{The complete cubic boundary proof}

We prove (8.1). More generally, for a nonnegative matrix of order three
and total sum \(s\) with a zero entry, homogeneity gives
\(R+C-5p/4\le s^3/16\). It suffices to take \(s=3\).

\subsection{Two scalar estimates}

Put \(f(t)=t^2(3-t)/4\) on \([0,3]\). If \(x,y\ge0\) and
\(x+y\le3\), then \(f(x)+f(y)\le27/16\). In fact, with
\(r=x+y,p=xy\),
\(4(f(x)+f(y))=3r^2-r^3+3p(r-2)\).
For \(r\le2\) this is at most \(r^2(3-r)\le4\); for
\(2\le r\le3\), use \(p\le r^2/4\) to get
\(4(f(x)+f(y))\le r^2(6-r)/4\le27/4\).

For a nonnegative matrix \(B\) of order two, write \(z\) for its
total sum, \(h,w\) for its row-product and column-product, and
\(q=\operatorname{per}B\). Then
\[
 q\ge\max\{0,(h+w)/2-z^2/8\}.                            \tag{A.1}
\]
Indeed \(h+w-2q=(b_{11}+b_{22})(b_{12}+b_{21})\le z^2/4\).

\subsection{Two zeros in one row or column}

After permutations, the first row is \((a,0,0)\). Let the other full
row sums be \(M\ge m\), so \(a+M+m=3\), and use \(z,h,w,q\)
for the lower-right block as in Section A.1. Then
\(R=aMm,C=(3-z)w,p=aq\).
Using (A.1) and maximizing the resulting piecewise linear expression
over \(0\le w\le z^2/4\) gives
\[
 R+C-\tfrac54p\le
 aMm+\frac{(3-z)z^2}{4}-h\min\{3-z,5a/8\}.                \tag{A.2}
\]
The breakpoint is \(w=z^2/4-h\), which lies in the interval because
\(0\le h\le z^2/4\). The two slopes are \(3-z\) and \(3-z-5a/8\),
so the maximum is at the breakpoint or the right endpoint.

If \(z\le M\), discard the nonpositive last term and use
\(aMm\le M(3-M)^2/4=f(3-M)\). Then
\((3-M)+z\le3\), and the first scalar estimate in Section A.1
proves the result.
If \(z=M+d>M\), then \(0<d\le m\) and \(h\ge Md\).
For the latter bound, the two block row sums add to \(M+d\), are
bounded by \(M,m\), and their product is minimized at an endpoint;
the smaller endpoint product is \(Md\), since
\(m(M+d-m)-Md=(m-d)(M-m)\ge0\).

If the minimum in (A.2) is \(3-z\), the right side is at most
\[
 aMm+\frac{(a+m-d)(M-d)^2}{4}
 \le f(3-M)+f(M-d)\le27/16.
\]
If it is \(5a/8\), it suffices to bound
\(T=aMm+(a+m-d)(M+d)^2/4-5aMd/8\).
Put \(\xi=2M-3\), \(\nu=a-m\). Direct expansion gives
\[
 \frac{27}{16}-T
 =\frac{\xi+3}{8}\left(\nu+\frac{5d}{8}\right)^2
       +\frac{N_d(\xi)}{512},                            \tag{A.3}
\]
where
\[
 N_d(\xi)=(56d+96)\xi^2+(167d^2+192d)\xi
                     +128d^3+117d^2+72d.
\]
Its discriminant as a quadratic in \(\xi\) is
\(-27d(29d^3+416d^2+896d+1024)\). Thus \(N_d>0\) for \(d>0\);
at \(d=0\) it is \(96\xi^2\). Since \(\xi+3=2M\ge0\),
(A.3) completes this case. Transposition handles two zeros in a column.

\subsection{Zeros in distinct rows and columns}

If no two zeros share a row or column, they form a partial matching of
size \(k=1,2,3\), which permutations place on the diagonal. On a face
with specified zeros maximize \(H(A)=R+C-5p/4\). If two maximizers
\(A,B\) are positive at all allowed positions, the cubic polynomial
\(t\mapsto H(tA+(1-t)B)\) is constant: at both zero and one its value
is the maximum and its derivative vanishes, because the segment extends
slightly beyond its endpoints within the face. A polynomial of degree
at most three cannot have two distinct double roots unless it vanishes.
Thus convex averages of these maximizers are still maximizers.

Treat the matching faces in the order \(k=3,2,1\). A boundary point
of each face either has two zeros in one row or column, already handled,
or belongs to a larger matching face. It remains to consider relative
interior maxima, for which the preceding averaging is justified.

For \(k=3\), average over simultaneous row and column permutations.
All six allowed entries become \(1/2\). Here \(R=C=1,p=1/4\),
and \(H=27/16\).

For \(k=2\), average with the transpose and with the simultaneous
swap of indices one and two. The matrix becomes
\[
 A=\begin{pmatrix}0&x&y\\x&0&y\\y&y&u\end{pmatrix},
 \qquad 2x+4y+u=3.
\]
Put \(t=x+y\). Then \(R=C=t^2(3-2t)\) and
\(p=x^2u+2xy^2\). If \(t\le3/4\),
\(H\le2t^2(3-2t)\le27/16\).
If \(t\ge3/4\), put \(x_0=2t-3/2\). The constraint \(u\ge0\)
gives \(x\ge x_0\), and expansion at fixed \(t\) gives
\[
 \begin{split}
 p-p(x_0)&=\frac{x-x_0}{2}
 \left[\left(6y+\frac32u-3\right)^2+\frac u4(3u+8y)\right]\ge0,\\
 p(x_0)&=\frac{(2t-3)^2(4t-3)}4,\\
 \frac{27}{16}-\left(2t^2(3-2t)-\frac54p(x_0)\right)
 &=\frac94(t-1)^2(4t-3)\ge0.
 \end{split}                                               \tag{A.4}
\]

For \(k=1\), place the zero at \((3,3)\), and average under independent
swaps of the first two rows and first two columns. The matrix becomes
\[
 A=\begin{pmatrix}x&x&y\\x&x&y\\z&z&0\end{pmatrix}.
\]
With \(U=y+z,V=yz,s=4x+2U\), direct expansion gives
\[
 \frac{s^3-16H(A)}2
 =32x^3-16x^2U+24xU^2+4U^3-(88x+16U)V
 \ge2x(4x-U)^2\ge0,
\]
where \(V\le U^2/4\) was used. These cases exhaust every zero
pattern and prove (8.1).

\section{Exact verification of the finite comparisons}

The three tables below contain the exact rational input for
Proposition 6.4. Their comparisons use only integer factorials and
rational arithmetic; the continuum deductions are Sections 4--6.

\subsection{Small-deficit rows (Table B.1)}

Each row satisfies (6.1), (6.2), and \(Q>1/10\) in (6.4).
When \(\eta=e_0\), the refinement test (6.2) is unnecessary.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(n\) & \(d\) & \(e_0\) & \(\eta\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & \(1/64\) & \(13/50\) & \(1/8\) \\
5 & \(6/625\) & \(9/40\) & \(1/10\) \\
6 & \(1/162\) & \(1/5\) & \(2/25\) \\
7 & \(432/117649\) & \(13/80\) & \(1/16\) \\
8 & \(945/524288\) & \(1/8\) & \(1/8\) \\
\end{longtable}
}

\subsection{Middle-interval rows (Table B.2)}

Each row satisfies the hypotheses of Lemma 6.3 and
\(\mathcal P(L),\mathcal P(U)>1/40\).

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(n\) & \(d_0\) & \(d_1\) & \(e_0\) & \(\eta\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & \(1/64\) & \(1/32\) & \(3593/10000\) & \(939/5000\) \\
4 & \(1/32\) & \(3/64\) & \(1109/2500\) & \(1237/5000\) \\
4 & \(3/64\) & \(1/16\) & \(1291/2500\) & \(3077/10000\) \\
4 & \(1/16\) & \(5/64\) & \(5823/10000\) & \(149/400\) \\
4 & \(5/64\) & \(189/2048\) & \(3189/5000\) & \(4379/10000\) \\
5 & \(6/625\) & \(114/3125\) & \(4351/10000\) & \(439/2000\) \\
6 & \(1/162\) & \(1/72\) & \(727/2500\) & \(1233/10000\) \\
7 & \(432/117649\) & \(585/117649\) & \(1871/10000\) & \(141/2000\) \\
\end{longtable}
}

\subsection{Upper-interval rows (Table B.3)}

Each row satisfies (6.9).

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(n\) & \(d\) & \(e_0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & \(189/2048\) & \(129/200\) \\
5 & \(114/3125\) & \(9/20\) \\
6 & \(1/72\) & \(31/100\) \\
7 & \(585/117649\) & \(21/100\) \\
8 & \(945/524288\) & \(1/7\) \\
\end{longtable}
}

\subsection{Verification procedure}

For each small-deficit row, compute \(\gamma_n,q_0,\rho,\mathcal B\) by (6.1).
Check \(0\le\eta\le e_0<1\), \(e_0^2\ge nd/(1-d)\),
and (6.2) when \(\eta<e_0\). Form \(m,A,Q\) from (6.4) and
check \(Q>1/10\). For each middle-interval row, perform the same margin
checks at \(d=d_1\), compute \(L,U,A_*,D_*,\kappa^2\), and check
\(0<L\le U\) and both values in (6.7) exceed \(1/40\).
For each upper-interval row check the two inequalities (6.9).
Finally sort the middle intervals in each dimension and check that
the first begins at the lower endpoint, adjoining endpoints agree,
and the last ends at the upper endpoint. At degree eight check equality
of the lower and upper endpoints directly. The infinite-range checks
are \(\gamma_9<1/1000\), the base inequality of Section 6.4, and
the exact rational evaluation (6.10).

For example the small-deficit row at \(n=4\) uses
\(\gamma_4=3/32,q_0=63/64,\rho=3591/3712\),
\(m=(3/32)(37/50)^4\), and \(\eta=1/8\).
Every subsequent operation is substitution into the displayed rational
formulas; no tolerance or floating comparison enters.

\section*{Acknowledgments}

The proofs in this paper were developed with substantial assistance from
GPT-5.6-sol, GPT-6 Astra, Claude Fable 5, and Claude Fable 5.1, under the
author's direction. The author reviewed the arguments and takes
responsibility for the final manuscript.

\end{document}